\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Real phase-map constants and countable atomic matrix balancing},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Completely bounded maps, rank, Gaussian random vectors, frames}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Real phase-map constants and matrix balancing]{Real phase-map constants and countable atomic matrix balancing}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\C}{\mathbb C}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\newcommand{\cb}{\mathrm{cb}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\F}{\mathbb F}\newcommand{\HS}{\mathrm{HS}}

\begin{document}
\begin{abstract}
We determine the optimal real-field comparison between the completely bounded norm (with real matrix amplifications) and the ordinary norm of finite rank-constrained coordinate maps: the dimension-free factor is \(\sqrt\pi r\Gamma(r/2)/(2\Gamma((r+1)/2))\). We prove positive definite internal matrix balancing for finite-rank atoms and extend it to countable atomic maps on arbitrary Hilbert spaces, with unconditional strong convergence and the exact finite-subfamily formula for the complete norm.
\end{abstract}
\maketitle
\section{Introduction}
For $\F=\R$ or $\C$ and Hilbert spaces $H,K$ over $\F$, write $\mathcal B(H,K)$ for bounded linear operators. Let $T_i:H\to K$, $1\le i\le N$, be finite rank operators. Consider the map
\[
 \Phi:\ell_\infty^N(\F)\to\mathcal B(H,K),\qquad
 \Phi(z)=\sum_{i=1}^N z_iT_i.
\]
If the scalar field is complex, its completely bounded norm is the usual operator-space norm; for the real field we use the analogous matrix amplification over $\R$. Explicitly,
\begin{align}
 C&=\|\Phi\|=\sup_{|z_i|=1}\Big\|\sum_i z_iT_i\Big\|
   =\sup_{\|x\|=\|y\|=1}\sum_i|\langle T_i x,y\rangle|,\label{eq:C}\\
 C_{\cb}&=\sup_{m\ge1}\sup_{\substack{W_i\in M_m(\F)\\\|W_i\|\le1}}
 \Big\|\sum_i W_i\otimes T_i:\F^m\otimes H\longrightarrow\F^m\otimes K\Big\|.\label{eq:Ccb}
\end{align}
Here \(M_m(\F)\) has the operator norm induced by the Euclidean norm on \(\F^m\), in particular the real spectral norm when \(\F=\R\). The first equality on the right follows by aligning the phases (signs in the real case) for each unit vector pair. All inner products below are linear in their first slot. We assume at least one $T_i$ is nonzero, and may discard zero atoms.

For rank-one atoms Tselishchev~\cite[Theorems~2.2 and~2.3]{T} proved uniform matrix amplification and scalar rescaling bounds as part of his solution of the unconditional Schauder-frame rescaling problem. In Section~2.6, Remarks~1--2, he asks for the sharp rank-one constant and the growth of the least uniform comparison factor for atoms of rank at most \(r\).

He \cite{He} (10 December 2026) answered the finite complex comparison in full: for target \(M_d(\C)\), his Theorem~1 gives the optimal factor \(sM_d^2/(dM_1M_s)\), \(s=\min(r,d)\), \(M_j=\Gamma(j+1/2)/\Gamma(j)\); his Theorem~3 gives the sharp uniform \(r/(M_1M_r)\), including its \(2\sqrt{r/\pi}\) asymptotic. The two-density formula, convex comparison of singular values, concave comparison of Gaussian radial means, and finite two-sided unitary orbit discretization in \cite[Sections~2--3]{He} give the proof mechanism. For rectangular complex maps between dimensions \(d,e\), replace the two radial factors \(M_d/\sqrt d\) by \(M_d/\sqrt d\) and \(M_e/\sqrt e\), and use the orbit of a rank-\(\min(r,d,e)\) partial isometry under \(U(e)\times U(d)\). This yields the rectangular formula directly; it is not a new norm comparison mechanism. The real formula is obtained by the same method with real Gaussian and orthogonal invariance.

Here we write the norm comparison in both fields and separate the positive matrix-weight factorization of the individual atoms from the comparison of the two norms. In rank one this reduces to He's scalar reciprocal rescaling \cite[Theorem~4]{He}. The countable extension treats genuine atomic maps, retaining the actual positive internal weights, rather than arbitrary maps on \(\ell^\infty\) not determined by their coordinate images. The finite complex rank-dependent question of Tselishchev is credited to He.

\subsection{Contributions relative to the complex comparison}
The finite complex rank-dependent comparison is due to He~\cite{He}; the present results concern the exact real-field constants and the countable atomic matrix-weight factorization. More precisely, the real exact constant in Theorem~\ref{thm:sharp} is obtained with the real Gaussian radial mean; the distinction is quantitative already at rank one, where \(\pi/2\) differs from \(4/\pi\). The complex theorem and its straightforward rectangular deduction are retained as context and to make the comparison transparent. Theorem~\ref{thm:duality} realizes the complete norm by positive definite matrices acting inside each minimal higher-rank factorization, rather than a scalar change of each atom. Theorem~\ref{thm:countable} then extracts a single compatible set of such weights for an entire countable family, proves convergence for every bounded phase sequence, and identifies its complete norm through finite restrictions. These statements concern only the genuinely atomic map. The argument uses the Gaussian comparison and Haar discretization of He, replacing unitary by orthogonal invariance for the real field. No earlier publication covering the real constants together with the countable positive-matrix formulation was identified in our targeted review.

Let $G_j$ be a standard Gaussian vector in $\F^j$ with independent entries normalized by $\mathbb E|g|^2=1$. Define
\[
 \gamma_j=\mathbb E\|G_j\|,\qquad b_\F=\mathbb E|g|=\gamma_1,\qquad R_j=\frac{\gamma_j}{\sqrt j}.
\]
\begin{theorem}\label{thm:sharp}
For $d=\dim H$, $e=\dim K$, and $1\le r\le\min(d,e)$, the optimal constant over all nonzero finite families $(T_i)$ of rank at most $r$ is
\begin{equation}\label{eq:fixed}
 \sup_{(T_i)}\frac{C_{\cb}}C=K_\F(d,e,r):=\frac{rR_d R_e}{b_\F\gamma_r}.
\end{equation}
Uniformly over all dimensions the optimal constant is $K_\F(r)=r/(b_\F\gamma_r)$, or explicitly
\begin{align}
 K_\C(r)&=\frac{2r\Gamma(r)}{\sqrt\pi\,\Gamma(r+1/2)}\sim\frac2{\sqrt\pi}\sqrt r,\label{eq:cconst}\\
 K_\R(r)&=\frac{\sqrt\pi\, r\Gamma(r/2)}{2\Gamma((r+1)/2)}\sim\sqrt{\frac\pi2}\sqrt r.\label{eq:rconst}
\end{align}
In particular $K_\C(1)=4/\pi$ and $K_\R(1)=\pi/2$.
\end{theorem}
For \(\F=\C\), the radial mean satisfies \(\gamma_j=M_j=\Gamma(j+1/2)/\Gamma(j)\) in the notation of \cite{He}. For square complex maps and the universal complex bound, Theorem~\ref{thm:sharp} is contained in \cite[Theorems~1 and~3]{He}; retaining the two dimensions gives the rectangular complex form, and replacing the scalar field gives the real version. The fixed-dimension constants are suprema over finite families, not an assertion that one finite family attains the supremum.

\section{Exact matrix balancing and duality}
We first identify the factorization norm underlying the estimates. The connection between frame rescaling and completely bounded factorization appears in the preceding work \cite[Sections~2.5, 4]{T}; the general Hilbert-space factorization used there is the Stinespring-type representation in \cite[Theorem~8.4]{Paulsen}. He \cite[Section~2.1]{He} gives the exact two-density formula for the finite complex norm; his rank-one reciprocal weight identity is \cite[Theorem~4]{He}. We include an argument that also yields positive definite internal matrix weights for higher-rank atoms. In finite dimensions take a minimal factorization $T_i=V_iU_i^*$, where $U_i:\F^{r_i}\to H$ and $V_i:\F^{r_i}\to K$ are injective and $r_i=\operatorname{rank} T_i$. Explicitly, given a singular value decomposition \(T_i=\sum_{j=1}^{r_i}s_{ij} f_{ij}e_{ij}^*\) with \(s_{ij}>0\), set \(U_i e_j=\sqrt{s_{ij}}e_{ij}\), \(V_i e_j=\sqrt{s_{ij}}f_{ij}\). Here \(e_j\) is the standard internal basis. For positive definite self-adjoint matrices $A_i$ on $\F^{r_i}$, put
\[
 a(A)=\Big\|\sum_i U_i A_iU_i^*\Big\|,\quad
 b(A)=\Big\|\sum_i V_i A_i^{-1}V_i^*\Big\|,\quad
 D=\inf_{A_i>0}\sqrt{a(A)b(A)}.
\]
These weights preserve the original atoms, since $T_i=(V_i A_i^{-1/2})(U_i A_i^{1/2})^*$. A density matrix means a positive semidefinite matrix of trace one on the stated domain. Matrix weights need not be canonical: another minimal factorization is obtained by \(U_i\mapsto U_i S_i\), \(V_i\mapsto V_i(S_i^*)^{-1}\) with invertible \(S_i\), because both internal factors have the prescribed full ranges and their product is fixed. The substitution \(A_i\mapsto S_i^{-1}A_i(S_i^*)^{-1}\) preserves the two weighted sums; the complete norm is independent of these coordinates.
\begin{theorem}\label{thm:duality}
For every finite family as above,
\begin{equation}\label{eq:duality}
 C_{\cb}=D=\max_{\rho,\sigma}\sum_i\|\sigma^{1/2}T_i\rho^{1/2}\|_{S_1},
\end{equation}
where $\rho$ runs over density matrices on $H$ and $\sigma$ on $K$. The infimum in $D$ is attained by positive definite weights with $a(A)=b(A)=D$.
\end{theorem}
\begin{proof}
We first prove the second equality. Let $X_i=U_i^*\rho U_i$ and $Y_i=V_i^*\sigma V_i$. For any positive definite $A_i$, the Schatten H\"older inequality applied to the two factors gives
\begin{align*}
 \|Y_i^{1/2}X_i^{1/2}\|_{S_1}
 &\le\|Y_i^{1/2}A_i^{-1/2}\|_{\HS}\|A_i^{1/2}X_i^{1/2}\|_{\HS}\\
 &=\sqrt{\Tr(A_i^{-1}Y_i)\Tr(A_iX_i)}\\
 &\le\frac12\left(\Tr(A_iX_i)+\Tr(A_i^{-1}Y_i)\right).
\end{align*}
The polar decompositions of $\sigma^{1/2}V_i$ and $\rho^{1/2}U_i$ show that
\begin{equation}\label{eq:polar}
 \|\sigma^{1/2}T_i\rho^{1/2}\|_{S_1}
 =\|Y_i^{1/2}X_i^{1/2}\|_{S_1}.
\end{equation}
Indeed the initial spaces of the two polar partial isometries are the supports of $Y_i$ and $X_i$, and left and right multiplication by them preserves every nonzero singular value of $Y_i^{1/2}X_i^{1/2}$. Multiplying all matrices $A_i$ by a common positive scalar $t$ sends $(a,b)$ to $(ta,b/t)$. Since both costs are positive for any nontrivial family, taking $t=\sqrt{b/a}$ gives $ta=b/t=\sqrt{ab}$, while $ta+b/t\ge2\sqrt{ab}$ for every $t>0$. This proves the asserted balancing property. Consequently $2D=\inf_A(a(A)+b(A))$, and the preceding inequalities yield $D\ge\max_{\rho,\sigma}\sum_i\|\sigma^{1/2}T_i\rho^{1/2}\|_{S_1}$.

For the converse set $h(A)=a(A)+b(A)$. A bounded sublevel set of $h$ is compact within the positive definite cone. To see this let $s_i^U,s_i^V>0$ be the smallest singular values of $U_i,V_i$. Their left inverses give
\[
 a(A)\ge(s_i^U)^2\|A_i\|,\qquad b(A)\ge(s_i^V)^2\|A_i^{-1}\|.
\]
To check these inequalities explicitly, the left inverse $U_i^+=(U_i^*U_i)^{-1}U_i^*$ has norm $1/s_i^U$. Since $U_i^+U_i=I$,
\[
 \|A_i\|=\|U_i^+(U_iA_iU_i^*)(U_i^+)^*\|
 \le(s_i^U)^{-2}\|U_iA_iU_i^*\|\le(s_i^U)^{-2}a(A).
\]
The last inequality holds because $0\preceq U_iA_iU_i^*\preceq\sum_jU_jA_jU_j^*$. The same argument applied to $V_i,A_i^{-1}$ proves the second estimate. Thus on $h(A)\le M$ every $A_i$ satisfies $(s_i^V)^2 I/M\preceq A_i\preceq M I/(s_i^U)^2$. Every eigenvalue stays bounded and bounded away from zero. Continuity gives a minimizer $A^\circ$. At this point $a=b$ by the scaling argument.

There is a variational expression
\[
 h(A)=\max_{\rho,\sigma} H_{\rho,\sigma}(A),\qquad
 H_{\rho,\sigma}(A)=\sum_i\Tr(A_iX_i)+\Tr(A_i^{-1}Y_i).
\]
The set of maximizing state pairs at $A^\circ$ is nonempty, compact and convex, because the function is affine in each state jointly. For $A=A_i^\circ$ positive definite and self-adjoint $E$, expansion via
$(A+tE)^{-1}=A^{-1}(I+tEA^{-1})^{-1}$ gives
\[
 (A+tE)^{-1}=A^{-1}-tA^{-1}EA^{-1}+O(t^2).
\]
For a tuple \(E\), choose \(\delta>0\) so that \(A_i^\circ+tE_i\succeq A_i^\circ/2\) for all \(|t|\le\delta\), for instance by taking \(\delta\|E_i\|\le\lambda_{\min}(A_i^\circ)/2\) on nonzero directions. The inverse norms are uniformly bounded on this interval, and the Taylor remainder is \(O(t^2)\) uniformly over all density-state pairs. Multiplying by the bounded state compression and taking traces, differentiating with respect to a self-adjoint tuple $E=(E_i)$ yields
\[
 dH_{\rho,\sigma}(A^\circ)[E]=\sum_i\Tr\bigl((X_i-(A_i^\circ)^{-1}Y_i(A_i^\circ)^{-1})E_i\bigr).
\]
The one-sided directional derivative of the maximum equals the maximum of these directional derivatives over active state pairs. For completeness, a fixed active pair gives a lower bound for the difference quotient. For the upper bound take a maximizing pair at $A^\circ+tE$; by compactness, along any subsequential upper limit it converges to an active pair at $A^\circ$. Uniform first-order Taylor expansion on a compact neighborhood inside the cone gives the desired upper bound. This proves the derivative formula.

The set of active gradient tuples is compact and convex, as the displayed gradient depends linearly on the states. The real vector space of tuples of self-adjoint matrices uses the pairing \(\sum_i\operatorname{Re}\Tr(G_i E_i)\), which is real even for complex self-adjoint matrices, and represents every real linear functional. If it did not contain zero, a strictly separating self-adjoint direction $E$ would have negative pairing with every active gradient. The directional derivative of $h$ would then be negative, contradicting minimality. Thus there are active states for which, simultaneously for all $i$,
\[
 X_i=(A_i^\circ)^{-1}Y_i(A_i^\circ)^{-1}.
\]
In particular $Y_i=A_i^\circ X_i A_i^\circ$, and
\[
 (X_i^{1/2}Y_iX_i^{1/2})^{1/2}=X_i^{1/2}A_i^\circ X_i^{1/2}.
\]
This holds also for singular \(X_i\), since the matrix on the right is positive semidefinite and squares to the matrix inside the root, whose positive square root is unique. In particular \(X_i=0\) if and only if \(Y_i=0\) at these active states, because \(A_i^\circ\) is invertible; both sides then vanish. Taking traces, using \eqref{eq:polar} and the active state identities, gives
\[
 2D=h(A^\circ)=2\sum_i\Tr(A_i^\circ X_i)
 =2\sum_i\|\sigma^{1/2}T_i\rho^{1/2}\|_{S_1}.
\]
This proves the density-state formula without a nonsingularity hypothesis on the compressions of the states.

To identify the complete norm, fix a collection $A$. On the direct sum of the internal spaces the analysis operator $x\mapsto(A_i^{1/2}U_i^*x)_i$ has norm $\sqrt{a(A)}$ and the synthesis operator $(x_i)\mapsto\sum_i V_iA_i^{-1/2}x_i$ has norm $\sqrt{b(A)}$. At each matrix level the operator between these two factors is block diagonal with blocks $W_i\otimes I_{r_i}$, hence a contraction if every $W_i$ is. Therefore $C_{\cb}\le D$.

For the reverse bound choose orthonormal eigenbases and write
\[
 \rho=\sum_{a=1}^d\lambda_a x_ax_a^*,\qquad
 \sigma=\sum_{b=1}^e\theta_b y_by_b^*.
\]
Take $m=\max(d,e)$, with the standard basis $(e_a)$ on $\F^m$, and choose unit vectors
\[
 \xi=\sum_a\sqrt{\lambda_a}e_a\otimes x_a,\qquad
 \eta=\sum_b\sqrt{\theta_b}e_b\otimes y_b.
\]
With $B_i=\sigma^{1/2}T_i\rho^{1/2}$, the pairing becomes
\[
 \langle (W_i\otimes T_i)\xi,\eta\rangle
 =\sum_{a,b}(W_i)_{ba}\,(B_i)_{ba}.
\]
Here $B_i$ is represented in the respective eigenbases, and padded with zeros to a square matrix. Let the padded $B_i$ have singular value decomposition $B_i=P_i\Sigma_iQ_i^*$. The trace pairing $\Tr(A^*B_i)$ equals $\sum_j( P_i^* A Q_i)_{jj}^{\!*}s_j$ on singular coordinates, whose absolute value is at most $\sum_j s_j$ for $\|A\|\le1$. Equality follows at the partial isometry $A=P_iQ_i^*$ on the support. In the complex matrix coefficient pairing above choose $W_i=\overline A$; in the real case $W_i=A$. The two pairings then coincide. This proves that the contraction supremum is exactly $\|B_i\|_{S_1}$. Choose each $W_i$ independently with pairing nonnegative real and maximal. It follows that $C_{\cb}\ge\sum_i\|B_i\|_{S_1}$ for every state pair. This completes the proof of \eqref{eq:duality} and shows in addition that the complete norm is attained at a matrix level at most $\max(d,e)$.
\end{proof}

\section{The Gaussian estimate}
We use the Gaussian comparison underlying \cite[Section~2.2]{He}, displaying it in both scalar fields and keeping the two radial means separate.
\begin{lemma}\label{lem:gaussian}
If $B:\F^d\to\F^e$ has rank at most $r$, then
\begin{equation}\label{eq:gaussrank}
 \mathbb E\|BG_d\|\ge\frac{\gamma_r}r\|B\|_{S_1}.
\end{equation}
For a density matrix $\rho$ on $\F^d$,
\begin{equation}\label{eq:gaussstate}
 \mathbb E\|\rho^{1/2}G_d\|\le R_d.
\end{equation}
\end{lemma}
\begin{proof}
Write $s_1,\ldots,s_r$ for the singular values of $B$ padded by zeros. Rotational invariance gives
\[
 \mathbb E\|BG_d\|=\mathbb E\left(\sum_{j=1}^r s_j^2|g_j|^2\right)^{1/2}.
\]
If $r>d$, the additional $g_j$'s can be introduced independently since their coefficients are zero. The right side is a symmetric convex function of the singular-value vector, by convexity of the Euclidean norm at each sample. Averaging the vector over all permutations gives the vector with common entry $\overline s=\sum_j s_j/r$. If $F(s)$ denotes the displayed expectation, invariance and Jensen give
\[
 F(s)=\frac1{r!}\sum_\pi F(\pi s)\ge
 F\left(\frac1{r!}\sum_\pi\pi s\right)=F(\overline s,\ldots,\overline s)
 =\frac{\gamma_r}{r}\sum_j s_j.
\]
Since $\sum s_j=\|B\|_{S_1}$ this is \eqref{eq:gaussrank}. Similarly, for eigenvalues $\lambda_j\ge0$ of $\rho$ summing to one, write $H(\lambda)=\mathbb E(\sum_j\lambda_j|g_j|^2)^{1/2}$. This is symmetric by the Gaussian coordinate law and concave by scalar concavity of the square root. Thus
\[
 H(\lambda)=\frac1{d!}\sum_\pi H(\pi\lambda)
 \le H\left(\frac1d,\ldots,\frac1d\right)
 =\gamma_d/\sqrt d .
\]
This establishes \eqref{eq:gaussstate}.
\end{proof}
For any states $\rho,\sigma$, put $B_i=\sigma^{1/2}T_i\rho^{1/2}$. Applying \eqref{eq:C} to $\rho^{1/2}G_d$ and $\sigma^{1/2}G_e$ with independent Gaussian vectors, and averaging, we obtain
\begin{align}
 C\,\mathbb E\|\rho^{1/2}G_d\|\,\mathbb E\|\sigma^{1/2}G_e\|
 &\ge\sum_i\mathbb E|\langle B_iG_d,G_e\rangle|\notag\\
 &=b_\F\sum_i\mathbb E\|B_iG_d\|\notag\\
 &\ge\frac{b_\F\gamma_r}{r}\sum_i\|B_i\|_{S_1}.\label{eq:gaussmain}
\end{align}
For the equality, condition on $G_d=g$. The deterministic vector $B_i g$ has length $\|B_i g\|$; rotational invariance of the independent $G_e$ makes its scalar product with $G_e$ distributed as $\|B_i g\|g_1$ (or conjugate in the complex convention, which preserves modulus). Therefore
$\E[|\langle B_iG_d,G_e\rangle|\mid G_d]=b_\F\|B_iG_d\|$. Taking expectation proves the equality. Theorem~\ref{thm:duality} and Lemma~\ref{lem:gaussian} give
\[
 C_{\cb}\le\frac{rR_dR_e}{b_\F\gamma_r}C.
\]
This is the upper bound in Theorem~\ref{thm:sharp}.

For later use we evaluate the Gaussian means explicitly. The real squared radius $\|G_j\|^2$ has gamma density with shape $j/2$ and scale $2$; for complex entries with real and imaginary parts of variance $1/2$, it has gamma density with shape $j$ and scale $1$. The radial densities follow by polar coordinates from the normalized Gaussian densities. Integrating the square root against them gives
\[
 \gamma_j=\begin{cases}
 \sqrt2\,\Gamma((j+1)/2)/\Gamma(j/2),&\F=\R,\\[2pt]
 \Gamma(j+1/2)/\Gamma(j),&\F=\C.
 \end{cases}
\]
In particular $b_\R=\sqrt{2/\pi}$ and $b_\C=\sqrt\pi/2$. Also $R_j\le1$ by Cauchy--Schwarz, and $R_j\to1$: writing $Z_j=j^{-1}\sum_k|g_k|^2$ gives $\mathbb E Z_j=1$ and $\operatorname{Var}(Z_j)=O(j^{-1})$, whence
\[
 |R_j-1|\le\mathbb E|\sqrt{Z_j}-1|\le\mathbb E|Z_j-1|\le\sqrt{\operatorname{Var}(Z_j)}\longrightarrow0.
\]
In the real and complex cases respectively the standard gamma-ratio asymptotic \(\Gamma(t+a)/\Gamma(t)=t^a(1+O(t^{-1}))\) gives the two different leading constants in \eqref{eq:cconst}--\eqref{eq:rconst}. These evaluations establish the formulas and asymptotics in \eqref{eq:cconst}--\eqref{eq:rconst} once sharpness is shown.

\section{Sharpness through finite Stiefel approximations}
The finite orbit argument is the same construction as \cite[Theorem~2]{He}, with independent actions on the two possibly unequal spaces and the real orthogonal case included.
Fix $1\le r\le\min(d,e)$. Let $U:\F^r\to\F^d$ and $V:\F^r\to\F^e$ be independent Haar-distributed orthonormal frames, obtained by taking the first $r$ columns of uniformly distributed orthogonal or unitary matrices. For unit $x\in\F^d$, $y\in\F^e$, the independent vectors $U^*x,V^*y$ have uniform directions in the respective $r$-spheres, independent of their radii. By ambient rotational invariance and the radial-direction decomposition of a Gaussian, their expected radii are
\[
 a_{d,r}=\frac{\gamma_r}{\gamma_d},\qquad a_{e,r}=\frac{\gamma_r}{\gamma_e}.
\]
Indeed, writing \(G_d=\|G_d\|\theta\), the radius and uniform spherical direction \(\theta\) are independent. For the coordinate projection \(P_r\), \(\gamma_r=\mathbb E\|P_rG_d\|=\gamma_d\mathbb E\|P_r\theta\|\), so \(a_{d,r}=\gamma_r/\gamma_d\); the same argument gives the formula in dimension \(e\). For independent uniform unit directions on $\F^r$, the expected modulus of their inner product is $c_r$, the mean absolute first coordinate of a uniform spherical vector. Since $b_\F=\gamma_r c_r$, we get
\begin{equation}\label{eq:frameavg}
 \mathbb E|\langle VU^*x,y\rangle|=a_{d,r}a_{e,r}c_r.
\end{equation}
This calculation includes $r=1$, in which the spherical direction is a sign or complex phase.

We construct actual finite families from this probability model. Cover each compact Stiefel manifold by finitely many relative open balls of radius \(\varepsilon/2\); successively subtract the union of preceding balls to form finitely many disjoint Borel cells of diameter at most \(\varepsilon\). Choose representatives $(U_i)$ and $(V_j)$ with respective positive cell probabilities $p_i,q_j$, discarding cells of probability zero. Set
\[
 T_{ij}=p_iq_j V_jU_i^*.
\]
Each $T_{ij}$ has exactly rank $r$, with $r$ singular values equal to $p_iq_j$. If $U,V$ lie in the corresponding cells, then
\[
 \|VU^*-V_jU_i^*\|\le\|V-V_j\|+\|U-U_i\|\le2\varepsilon.
\]
For every unit pair $(x,y)$ the finite weighted average of $|\langle V_jU_i^*x,y\rangle|$ differs from \eqref{eq:frameavg} by at most $2\varepsilon$, uniformly. Therefore \eqref{eq:C} gives $C\le a_{d,r}a_{e,r}c_r+2\varepsilon$. In the state formula \eqref{eq:duality}, choose $\rho=I_d/d$, $\sigma=I_e/e$. It follows that
\[
 C_{\cb}\ge\sum_{i,j}\frac{\|T_{ij}\|_{S_1}}{\sqrt{de}}=\frac r{\sqrt{de}}.
\]
Letting $\varepsilon\downarrow0$ shows that the supremum of the norm ratios is at least
\[
 \frac{r}{\sqrt{de}\,a_{d,r}a_{e,r}c_r}
 =\frac{r\gamma_d\gamma_e}{\sqrt{de}\,b_\F\gamma_r}
 = K_\F(d,e,r).
\]
This proves \eqref{eq:fixed}. Taking $d=e\to\infty$ and using $R_d\to1$ gives the sharp universal constant already evaluated above.

\section{Countable families and matrix-weight factorization}
\begin{theorem}\label{thm:countable}
Let $H,K$ be arbitrary real or complex Hilbert spaces and $T_i:H\to K$ a countable family of rank at most $r$. Suppose
\[
 C=\sup_{F\subset\N\text{ finite}}\sup_{|z_i|=1}\Big\|\sum_{i\in F}z_iT_i\Big\|<\infty.
\]
Then for any minimal injective factorizations $T_i=V_iU_i^*$ of its nonzero atoms there exist positive definite matrices $A_i$ for which
\begin{equation}\label{eq:infbounds}
 \sum_i\|A_i^{1/2}U_i^*x\|^2\le K_\F(r)C\|x\|^2,\qquad
 \sum_i\|A_i^{-1/2}V_i^*y\|^2\le K_\F(r)C\|y\|^2.
\end{equation}
In particular $\Phi(z)x=\sum_i z_iT_ix$ converges in $K$ for every $z\in\ell^\infty(\F)$, unconditionally, and $\|\Phi\|_{\cb}\le K_\F(r)C$. The complete norm of this actual atomic map equals the supremum of its finite-subfamily complete norms.
\end{theorem}
\begin{proof}
If $C=0$ all atoms vanish. Otherwise discard zero atoms. For each \(N\), put \(H_N=\operatorname{span}\bigcup_{i\le N}\operatorname{ran}U_i\subset H\), \(K_N=\operatorname{span}\bigcup_{i\le N}\operatorname{ran}V_i\subset K\). These are finite-dimensional without a separability assumption. Every \(T_i\) for \(i\le N\) vanishes on \(H_N^\perp\) and has range in \(K_N\), so restriction to these spaces preserves the scalar and all matrix-level norms. Apply the finite theorem there (or stop if the nonzero family is finite). Lemma~\ref{lem:gaussian} allows zero padding when a span has dimension below $r$. The universal bound and Theorem~\ref{thm:duality} give weights $A_i^{(N)}$ balanced so that both factor norms squared are at most $K_\F(r)C$. For each fixed index, the smallest singular values of its two injective factors imply the spectral enclosure
\[
 \frac{(s_i^V)^2}{K_\F(r)C}I
 \le A_i^{(N)}\le\frac{K_\F(r)C}{(s_i^U)^2}I,\qquad N\ge i.
\]
The displayed spectral intervals are fixed compact subsets of the positive definite cone, one for each \(i\). Their bounds follow from the left-inverse estimates of Theorem~\ref{thm:duality}. Choose recursively subsequences converging for the first index, then the second, and so on, and take the increasing diagonal subsequence; each fixed index eventually lies in every relevant subsequence, yielding a positive definite limit \(A_i\). For any finite initial set, the positive sums of the squares of both weighted factors pass to the limit, retaining their norm bounds. Monotone convergence of these nonnegative quadratic forms proves \eqref{eq:infbounds}.

Let $\mathcal E=\bigoplus_i\F^{r_i}$. The inequalities define bounded maps
\[
 L:H\to\mathcal E,\quad Lx=(A_i^{1/2}U_i^*x)_i,
 \qquad R:K\to\mathcal E,\quad Ry=(A_i^{-1/2}V_i^*y)_i.
\]
Both have norm at most $\sqrt{K_\F(r)C}$. Let $D_z$ be the block diagonal scalar multiplication operator on $\mathcal E$, with block $z_i I_{r_i}$. For a finite index set $J$ let $P_J$ be the coordinate projection on $\mathcal E$. The finite sum is exactly
\[
 R^*P_J D_z Lx=\sum_{i\in J}V_iA_i^{-1/2}z_i A_i^{1/2}U_i^*x
 =\sum_{i\in J}z_iT_ix.
\]
For fixed $x$ the tail estimate is
\[
 \|R^*(I-P_J)D_zLx\|
 \le\|R\|\|z\|_\infty
       \left(\sum_{i\notin J}\|A_i^{1/2}U_i^*x\|^2\right)^{1/2}.
\]
The last sum tends to zero along arbitrary finite exhaustions by \eqref{eq:infbounds}. This establishes \(\Phi(z)=R^*D_zL\) with unconditional convergence in the strong operator topology. Tensoring with $\F^m$ and replacing $D_z$ by the diagonal blocks $W_i\otimes I_{r_i}$ proves the complete bound for the actual infinite map. Every finite subfamily is obtained by setting other inputs to zero, so its complete norm is at most that of the infinite map. Conversely fix a matrix size and a tuple of contractions \(W_i\). The finite coordinate projections on \(\F^m\otimes\mathcal E\) converge strongly to the identity. Thus the infinite amplified factorization is the strong limit of its finite sums; if the supremum of their complete norms is \(C_*\), then for each vector \(\xi\) its limiting output norm is at most \(C_*\|\xi\|\). Taking the operator norm and then the matrix-level supremum gives the reverse inequality. This proves the exact supremum assertion.
\end{proof}
If instead one assumes unconditional convergence of $\sum_i T_ix$ for every $x$, the finite signed sums are pointwise bounded by unconditional convergence of the vector series. Any real coefficient vector with entries in \([-1,1]\) is a convex combination of sign vectors (the extreme points of the cube). For complex unimodular coefficients, split into real and imaginary parts and use the triangle inequality to obtain
\[ \sup_{|z_i|=1}\Big\|\sum_{i\in F}z_i T_i x\Big\|\le2\sup_{\epsilon_i\in\{-1,1\}}\Big\|\sum_{i\in F}\epsilon_iT_i x\Big\|. \] The uniform boundedness principle supplies the hypothesis on $C$. The weights in \eqref{eq:infbounds} are matrix-valued for higher-rank atoms; no assertion that a scalar weight for each higher-rank operator is sufficient is made. The rank-dependent constants concern finite phase maps and their genuinely atomic countable extensions. A general bounded map on $\ell^\infty$ need not coincide with the map reconstructed from its values on the coordinate vectors; we make no assertion about non-atomic components.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, literature examination, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.
\par\noindent\textit{Lean 4 formalization.} The numbered results are formalized in Lean 4; the source and verification information are available at \href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/85596ce67602f31672225dd8f514939f6ca0e586/real-phase-map-constants-and-countable-atomic-matrix-balancing}{the fixed paper-specific repository commit.}

\end{document}